\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage[section]{placeins}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}

\theoremstyle{definition}
\newtheorem{definition}{Definition}
\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\E}{\mathbb{E}}
\renewcommand{\Pr}{\mathbb{P}}

\title{No overlap-gap barrier for random planar TSP,\\ and a locality condition sufficient for solving it exactly on average}
\author{Omar Shehab\\ \small Hudson Valley Theorists, NY\\ \small \href{mailto:shehab@hvts.ai}{\texttt{shehab@hvts.ai}}}
\date{28 December 2026}

\begin{document}
\maketitle

\begin{abstract}
We ask whether the overlap gap property (OGP), the main tool for proving average-case hardness of random optimisation problems against stable algorithms, can say anything about the Euclidean travelling salesman problem on $n$ uniform random points in the unit square.
An interpolation argument shows that no ensemble OGP holds at relative accuracy $\varepsilon\gtrsim1/\log n$, because a stable polynomial-time algorithm --- Karp's partitioning scheme with exactly solved cells of $\Theta(\log^2 n)$ points --- reaches that accuracy.
Applied to the optimum itself, the same argument rules out an ensemble OGP at \emph{any} accuracy, exact solution included, unless the optimal tour is chaotic: unless some one-point resampling rewires a constant fraction of it.
We then give a sufficient condition for exact average-case tractability in terms of the coupling range of the optimum: if a local rule that solves each radius-$r$ window exactly fails at a point with probability $p(r)$, the optimum can be computed with high probability in time $n\,2^{O(r^\ast_n)}$ by an algorithm that is given $r^\ast_n$, where $r^\ast_n$ is the least radius beyond which the rule is, with high probability, correct at every point simultaneously, and a union bound over the $n$ points controls it through $p$. This is polynomial when $r^\ast_n=O(\log n)$. We prove no converse: slow decay of $p$ would not show that the problem is hard.

We then report numerical measurements bearing on that locality. None of them measures error against the true optimum. The TSP tours are produced by the LKH heuristic and are not certified optimal. Among instances whose LKH tour was reproduced by a second solve, moving one point changed at most $15\%$ of the tour's edges at $n=250$ and at most $4\%$ at $n=1000$. In $200$ Poisson discs of radius $22$ mean spacings, the LKH tours of two successive nested windows around the centre disagree about the centre's two edges at a rate that falls from $0.71$ for the smallest pair of windows to $0.15$ for the largest. An exponential fitted to these rates has decay length $9.1$ spacings; this describes disagreement between successive windows over the range $r\le22$, it is not an estimate of the window rule's error $p(r)$ or of its tail, and a power law fits equally well. A variant of the rule that takes its boundary crossings from a heuristic global tour decays no faster. The same nested-window test for the minimum-weight 2-factor and the minimum-weight matching, both solved exactly but on $12$-nearest-neighbour graphs, gives rates that fall as slowly, so at these scales the test does not distinguish the TSP from a problem in P. A separate margin test for those two problems, also on $12$-nearest-neighbour graphs, solves each disc twice, the second time forbidding the centre's optimal edges: in $16\%$ of the $400$ discs the alternating cycle on which the two solutions differ reaches the edge of the disc. Repeating the margin test for the matching on the same realisations in a disc half again as wide moves individual discs a great deal in both directions but leaves the distribution almost unchanged. We relate assumption (L) to the cluster bound of Chatterjee and Ray, of which it is a strict strengthening. Finally, since every method we know of buys only constant accuracy from a fixed time budget per point, the sub-second regime of robotic planning on large instances lies inside the range where the first theorem already rules an overlap gap out.
\end{abstract}

\paragraph{Provenance.} This note was produced in a working session with Claude (Anthropic). Claude proposed the interpolation argument of Lemma~\ref{lem:interp}, wrote and ran every experiment reported here, produced the figures and drafted the text. The author set the direction, chose which lines to pursue and is responsible for the mathematical content. The proofs are elementary and are not machine-checked. Every numerical claim traces to a recorded run.

\section{Introduction}

Given $n$ points in the plane, the Euclidean travelling salesman problem asks for the shortest closed tour through all of them. It is NP-hard \cite{GGJ76,Papadimitriou77}, but only weakly so: it admits a polynomial-time approximation scheme \cite{Arora98,Mitchell99}, it can be solved exactly in time $2^{O(\sqrt n)}$, which is tight under the exponential time hypothesis \cite{deBerg23}, and modern solvers settle instances with tens of thousands of cities \cite{ABCC06}.

This note concerns the problem on \emph{random} input: $n$ points drawn independently and uniformly from the unit square. The value of the optimum has been understood since Beardwood, Halton and Hammersley \cite{BHH59}, who showed that $L^\ast(X)/\sqrt n$ converges almost surely to a constant $\beta$; the optimum concentrates sharply about its mean \cite{RheeTalagrand89,Steele97}. The computational question is open in both directions. Karp's partitioning scheme \cite{Karp77} returns a $(1+o(1))$-optimal tour in polynomial time, so approximation is easy on random instances. For exact solution there is neither a polynomial-time algorithm nor a hardness result. What is known is narrower and indirect: Frieze and Pegden \cite{FriezePegden16} prove that the Held--Karp bound \cite{HeldKarp70} is strictly below $\beta$, which forces LP-based branch and bound to take $e^{\Omega(n/\mathrm{polylog}\,n)}$ steps on a random instance, and Trevisan \cite{Trevisan00} proves worst-case APX-hardness once the dimension reaches $\log n$. In the mean-field, random-link version of the problem the limit is by contrast known exactly, first by the replica method \cite{MezardParisi86} and later rigorously \cite{Wastlund10}.

\paragraph{Why one would look for an obstruction.} Over the past decade the overlap gap property (OGP) has become the standard route to average-case hardness. Beginning with the limits of local algorithms on sparse random graphs \cite{GamarnikSudan17}, it has been developed into a general barrier: if the near-optimal solutions of a random instance cluster so that no two of them have overlap in a forbidden band, then no sufficiently \emph{stable} algorithm can find one \cite{Gamarnik21}, and the same mechanism yields low-degree hardness \cite{GJW20}. The method has given algorithmic thresholds, some of them tight, for random $k$-SAT \cite{BreslerHuang21}, maximum independent set \cite{Wein22} and spin glasses \cite{HuangSellke22}. Random planar TSP is a conspicuous omission from that list, and we could find no work applying overlap-gap or low-degree arguments to it. The physics literature hints at why: the excess cost of tours at edge distance $\delta$ from the optimum scales as $\delta^3$ \cite{AldousPercus03}, and no replica-symmetry breaking is observed in two or more dimensions \cite{Schawe18}. Neither observation is a proof, and neither says what a barrier would have to look like.

\paragraph{What this note shows.} We give an interpolation argument (Lemma~\ref{lem:interp}) that converts any sufficiently stable $\varepsilon$-optimal algorithm into a refutation of the overlap gap property, and apply it twice. Theorem~\ref{thm:A} rules out an ensemble OGP for every $\varepsilon\ge C/\log n$, unconditionally, with Karp's scheme as the witness. Theorem~\ref{thm:B} rules it out at \emph{every} accuracy, exact solution included, under a hypothesis (L) that one point of the input changes $o(n)$ edges of the optimal tour; equivalently, an OGP barrier would require a single point to rewire a constant fraction of the optimum, which is what we call chaos in this note. Theorem~\ref{thm:C} then gives a sufficient condition for exact average-case tractability: an algorithm given the coupling range $r^\ast_n$ of the optimum finds the optimum with high probability in time $n\,2^{O(r^\ast_n)}$, which is polynomial when $r^\ast_n=O(\log n)$. So locality of the optimum would both close the OGP route and make the problem tractable on average. We prove no converse, and a slowly decaying local rule would not show hardness. The remainder of the note reports numerical measurements bearing on that locality. The TSP tours in them come from a heuristic and are not certified optimal, and the measurements turn out to be limited by the size of the samples we can solve. Figure~\ref{fig:phase} summarises the change.

\begin{figure}[!tb]
\centering
\includegraphics[width=\textwidth]{fig1_phase_before_after.png}
\caption{Where average-case hardness of random Euclidean TSP could live, before and after this note (schematic; uniform points in $[0,1]^d$, dimension across, target accuracy $1/\varepsilon$ up). (a) The known landscape: polynomial time at constant and $1/\mathrm{polylog}$ accuracy in fixed dimension \cite{Karp77,Arora98}, worst-case APX-hardness at $d=\log n$ \cite{Trevisan00}, an exponential lower bound for LP-based branch-and-bound at exact accuracy \cite{FriezePegden16}, and a large region where nothing is known. (b) This note's results in the $d=2$ column. The solid band is unconditional: no overlap-gap property for $\varepsilon\ge C/\log n$ (Theorem~\ref{thm:A}). The hatched band is conditional on the locality hypothesis (L): no overlap-gap property at any accuracy (Theorem~\ref{thm:B}). The star marks Theorem~\ref{thm:C}, which bounds exact solution time by the coupling range $r^\ast_n$. Whether the optimum stabilises, on which both (L) and the size of $r^\ast_n$ depend, is open.}
\label{fig:phase}
\end{figure}

\paragraph{Why the question matters.} Beyond the specific problem, the hypothesis we isolate is a statement about the Poisson point process rather than about an algorithm: it asks whether the optimal tour \emph{stabilises} in the sense of Penrose and Yukich \cite{PenroseYukich01,PenroseYukich03}. In that form it sits beside what is known for minimal matchings of point processes \cite{HJW22}, the stability of random optimisation problems under small perturbations \cite{ChatterjeeRay24}, and the general theory of chaos in disordered systems \cite{Chatterjee14}. A proof either way would be of interest independently of complexity.

\paragraph{Robotics and physical AI.} For these fields random instances are closer to the operating regime than adversarial ones. The canonical example is dynamic vehicle routing: Bertsimas and van Ryzin \cite{BertsimasVanRyzin91} analyse demands arriving as a Poisson process in a planar region, and the heavy-traffic performance of their policies is governed by the same constant $\beta$; the analysis has since been extended to vehicles with turning constraints \cite{Savla08}. Coverage, inspection, warehouse picking and multi-target surveillance all generate point sets far closer to a random sample than to an adversarial construction. Worst-case NP-hardness is therefore a poor guide to whether a planner will struggle on the instances a robot actually meets, and Proposition~\ref{prop:D} makes the gap precise: the long chains of points that worst-case reductions use as wires do not occur in a random instance beyond $\Theta(\log n)$ points, so hardness in this setting cannot be imported from the worst case but must come from how the global tour couples such pieces together.

The second connection is to learned solvers. Points drawn uniformly from the unit square are the benchmark distribution of neural combinatorial optimisation: they are what pointer networks \cite{Vinyals15} and attention-based routing models \cite{Kool19} are trained and evaluated on. Stability-based lower bounds are the tools that would establish a fundamental limit for such models wherever the trained model is stable in the sense these arguments exploit, as has been argued for message-passing networks on sparse random graphs \cite{Gamarnik23}. Theorem~\ref{thm:A} says that no such limit exists above accuracy $C/\log n$, and Theorem~\ref{thm:B} that under (L) none exists at any accuracy: whatever bounds a learned solver on this distribution, it is not an overlap gap. Theorem~\ref{thm:C} points the other way: if the optimum stabilises, then a purely local rule computes it exactly, and a local rule is something such architectures can represent. Locality of the optimum would thus suffice both for tractability on average and for a local architecture to contain an exact solver; we do not show that it is necessary for either.

\paragraph{A real-time budget.} Robotic planners do not get to run to convergence; a replanning loop that must close in well under a second gives the solver a budget of microseconds per point. This constraint meets the theory in this note in two ways.

Theoretically, a real-time budget keeps the accuracy in the range Theorem~\ref{thm:A} already settles. In the Karp family that proves Theorem~\ref{thm:A}, cells of $m$ points are solved exactly at cost $2^{O(\sqrt m)}$ each and the relative excess is $O(1/\sqrt m)$, so a budget of $B$ per point allows $\sqrt m=O(\log B)$ and an excess of order $1/\log B$: each halving of $\varepsilon$ costs a squaring of the time. This is a statement about one family and not a lower bound, but we know of no method that does better in kind: with a fixed budget per point, partitioning schemes and local search alike deliver a constant $\varepsilon$, and a constant exceeds $C/\log n$ once $n$ is large. In that regime Theorem~\ref{thm:A} applies: whatever limits a real-time planner on large random instances, it is not an overlap-gap barrier.

Practically, the provably stable family pays heavily for its stability. Figure~\ref{fig:realtime}a measures it in C on one core: at $n=5000$ it returns a tour $46\%$ above the LKH reference in $1.3$\,ms and $33\%$ above it in $0.70$\,s, while LKH itself needs $277$\,s on the same instance. Spending $540$ times longer buys $13$ percentage points. The reason is visible in Figure~\ref{fig:realtime}b: at the cell sizes a millisecond budget allows, between a quarter and a third of the tour's length is spent not inside the cells but on the joins between them. For this family the binding constraint is the cell boundary, not the optimisation inside the cells. These numbers are not the state of the art in fast heuristics. On the same instances a plain 2-opt and Or-opt local search over neighbour lists, started from a space-filling-curve tour, reaches $10\%$ above the reference in $13$\,ms at $n=5000$ and $7\%$ in $2.5$\,ms at $n=1000$. At $n=5000$ that is three times closer to the reference than the best Karp setting, in a fiftieth of the time. Tuned implementations do better still \cite{JohnsonMcGeoch02}. What such methods give up is the stability guarantee.

\begin{figure}[!tb]
\centering
\includegraphics[width=\textwidth]{fig8_realtime.png}
\caption{What a real-time budget buys from the provably stable family. (a) Tour length above the LKH reference against wall-clock time for the Karp-cell algorithm of Theorem~\ref{thm:A}, implemented in C, on single uniform instances with $n=1000$ and $n=5000$; points are cell sizes $m=3,4,6,8,12,16$, and the stars mark LKH itself at $5.4$\,s and $277$\,s. Diamonds are a 2-opt and Or-opt local search on the same two instances, which carries no stability guarantee. The dash-dotted line is the accuracy scale $1/\log n$ at $n=5000$ (the constant $C$ of Theorem~\ref{thm:A} is not computed); this family's whole sub-second range lies far above it. (b) The share of tour length spent joining cells rather than inside them, which is where the excess comes from at the cell sizes a millisecond budget allows. Cells above $16$ points are split before solving, which is why $m=16$ is worse than $m=12$.}
\label{fig:realtime}
\end{figure}

Two consequences follow for practice. First, accuracy here comes without a stability guarantee: LKH is by far the most accurate of the three methods, but, as Figure~\ref{fig:main}a shows, a single point moving can rewire tens of its edges, so a warm-started replanner cannot assume its previous answer survives. The Karp family has the opposite profile, provably changing $O(\log^2 n)$ edges per moved point, which is what makes it the witness in Theorem~\ref{thm:A} and also what makes it incrementally updatable. Second, whether one can have both is the locality question. If the optimum stabilises, a local repair is sound and Theorem~\ref{thm:C} gives exact answers from bounded windows. Section~\ref{sec:numerics} shows how far the evidence is from that: the LKH tours of windows of radius $8$ and $11$ spacings still disagree with those of the next larger window about the centre's edges in $27\%$ and $22\%$ of samples, and for the TSP's polynomial-time relatives, solved exactly on $12$-nearest-neighbour graphs, the cheapest competing answer lies within about $2.5$ spacings for half the points but reaches the edge of the largest sample we can solve exactly for $16\%$. These are not error rates against the true optimum, but they suggest that a real-time local replanner should expect to be wrong at a substantial minority of points, some of them at long range; how that fraction falls with the window is what the open problems below ask.

\section{Setting}

Let $X=(X_1,\dots,X_n)$ be i.i.d.\ uniform in $[0,1]^2$. A tour is a Hamiltonian cycle $T$ on the labels $[n]$, with edge set $E(T)$ and length $L_X(T)$; $T^\ast(X)$ denotes the optimal tour, which is almost surely unique. A tour is \emph{$\varepsilon$-optimal} if $L_X(T)\le(1+\varepsilon)L^\ast(X)$. Since $L^\ast(X)\sim\beta\sqrt n$ almost surely \cite{BHH59}, relative accuracy $\varepsilon$ corresponds to absolute excess $\varepsilon\beta\sqrt n$. The \emph{overlap} of two tours is
\[
 q(T,T') = |E(T)\cap E(T')|/n .
\]

\paragraph{Resampling path.} Let $X'$ be an independent copy and $\pi$ a uniform random order of $[n]$. The instance $X^{(k)}$ replaces the points $\pi(1),\dots,\pi(k)$ of $X$ by those of $X'$; consecutive instances differ in one point, and $X^{(0)}=X$, $X^{(n)}=X'$.

\begin{definition}[Ensemble OGP]
$\mathrm{OGP}(\varepsilon,\nu_1,\nu_2)$ holds if, with high probability,
(i) for all $k,l$ and all $\varepsilon$-optimal $T$ for $X^{(k)}$ and $T'$ for $X^{(l)}$, $q(T,T')\notin(\nu_1,\nu_2)$; and
(ii) every such pair with $k=0$, $l=n$ has $q(T,T')\le\nu_1$.
\end{definition}

This is the form used to rule out stable algorithms \cite{GamarnikSudan17,Gamarnik21,GJW20}; multi-OGP \cite{Wein22} and branching \cite{HuangSellke22} variants block algorithms through the same stability mechanism, and the arguments below apply to them in the same way.

\section{The interpolation lemma and two consequences}

\begin{lemma}\label{lem:interp}
Suppose a map $A$ sends each $X^{(k)}$ to an $\varepsilon$-optimal tour, with $q(A(X^{(0)}),A(X^{(n)}))\le\nu_1$ and
\[
 \max_k\, |E(A(X^{(k)}))\,\triangle\,E(A(X^{(k+1)}))| \le s\,n,\qquad s<\nu_2-\nu_1 .
\]
Then $\mathrm{OGP}(\varepsilon,\nu_1,\nu_2)$ fails.
\end{lemma}

\begin{proof}
Let $f(k)=q(A(X^{(0)}),A(X^{(k)}))$. Then $f(0)=1$, $f(n)\le\nu_1$ and $|f(k+1)-f(k)|\le s$, which is less than the width of the band; so some $k$ has $f(k)\in(\nu_1,\nu_2)$, contradicting (i).
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=0.55\textwidth]{fig2_interpolation.png}
\caption{The interpolation argument (Lemma~\ref{lem:interp}) on real data. Overlap between the near-optimal tour of a uniform instance with $n=500$ points and the near-optimal tour after $k$ points have been replaced one at a time, for two resampling paths (LKH tours, measured at $k=1,2,4,\dots,500$). The dashed line is $(1-k/n)^2$, the overlap if only edges at replaced points changed. The hatched band is illustrative: an overlap-gap property would forbid overlaps in some band $(\nu_1,\nu_2)$. Because one step changes few edges (Figure~\ref{fig:main}a), the overlap moves in small steps from $1$ to about $0$ and must pass through any band.}
\label{fig:interp}
\end{figure}

\begin{theorem}[no OGP above $1/\log n$]\label{thm:A}
There is an absolute constant $C$ such that, for every $\varepsilon\ge C/\log n$ and every fixed band $0<\nu_1<\nu_2<1$, $\mathrm{OGP}(\varepsilon,\nu_1,\nu_2)$ fails. The witness is a polynomial-time algorithm.
\end{theorem}

\begin{proof}
Fix $c>0$ and set $m=\lceil c\log^2 n\rceil$.

\emph{The algorithm $A$.} Cut $[0,1]^2$ into $K=\lceil\sqrt{n/m}\,\rceil^2$ congruent square cells of side $\ell=K^{-1/2}\le\sqrt{m/n}$, and order them along a serpentine path, so that consecutive cells share a side. For each cell $Q$, let $T_Q$ be an optimal tour of $X\cap Q$, computed by the exact algorithm of \cite{deBerg23}. In each $T_Q$ mark two distinct edges, determined by $T_Q$ alone: the \emph{in-edge}, whose midpoint is nearest the side shared with the previous cell, and the \emph{out-edge}, the nearest other edge to the side shared with the next cell (the first cell needs no in-edge and the last no out-edge). Join the cell tours along the serpentine order. To join the tour built so far, whose last cell is $P$, to $T_Q$, delete the out-edge $\{a,b\}$ of $T_P$ and the in-edge $\{u,v\}$ of $T_Q$, and add the cheaper of $\{a,u\},\{b,v\}$ and $\{a,v\},\{b,u\}$. Either choice joins two disjoint cycles into one. $A$ depends only on the positions of the points, so it commutes with relabelling.

\emph{A good event.} Each cell count $N_Q$ is binomial with mean $n/K\in[m/2,m]$ for large $n$. By Chernoff's bound, $\Pr(N_Q\notin[m/4,2m])\le 2e^{-m/16}=n^{-\omega(1)}$. A union bound over the $K$ cells and the $n+1$ instances on the path shows that, with high probability, on every instance every cell holds between $m/4$ and $2m$ points (in particular at least three, so the in- and out-edges exist). Off this event let $A$ return the tour that visits the points in order of their first coordinate, which also commutes with relabelling.

\emph{Running time.} Each cell holds at most $2m$ points, so each $T_Q$ costs $2^{O(\sqrt{2m})}=n^{O(\sqrt c)}$, and the joins cost $O(m)$ each. The total is polynomial.

\emph{Accuracy.} A join replaces two edges inside $P\cup Q$ by two edges inside $P\cup Q$, so it adds at most $2\,\mathrm{diam}(P\cup Q)=2\sqrt5\,\ell$. Hence $L_X(A(X))\le\sum_Q L_{\mathrm{TSP}}(X\cap Q)+2\sqrt5\,K\ell$. The standard boundary-functional argument (\cite{Karp77,Steele97}) gives $\sum_Q L_{\mathrm{TSP}}(X\cap Q)\le L^\ast(X)+C_1\sum_Q\mathrm{per}(Q)=L^\ast(X)+4C_1K\ell$. With $K\ell=\sqrt K\le 2\sqrt{n/m}$,
\[
 L_X(A(X))\le L^\ast(X)+C_2\sqrt{n/m}.
\]
By concentration of $L^\ast$ around its mean $\sim\beta\sqrt n$ \cite{Steele97} and a union bound over the path, $L^\ast\ge\beta\sqrt n/2$ on every instance with high probability. Then $A$ is $\varepsilon$-optimal with $\varepsilon=2C_2/(\beta\sqrt m)\le C/\log n$ once $c$ is fixed.

\emph{Stability.} $X^{(k)}$ and $X^{(k+1)}$ differ in one point, which changes the contents of at most two cells. Only those cells' tours, their in- and out-edges, and the at most four joins in which they take part can change. So
\[
 |E(A(X^{(k)}))\triangle E(A(X^{(k+1)}))|\le 2(2m+2m)+16=O(\log^2 n),
\]
and $s=O(\log^2 n/n)<\nu_2-\nu_1$ for large $n$.

\emph{Independent endpoints.} $X^{(0)}$ and $X^{(n)}$ are independent, and $A$ commutes with relabelling, so every pair $\{i,j\}$ is an edge of $A(X^{(n)})$ with probability $2/(n-1)$, independently of $A(X^{(0)})$. Hence $\E|E(A(X^{(0)}))\cap E(A(X^{(n)}))|=2n/(n-1)$, and by Markov's inequality $q(A(X^{(0)}),A(X^{(n)}))\le\nu_1$ with high probability.

Lemma~\ref{lem:interp} now applies, on the good event, along the whole path.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig3_karp_cells.png}
\caption{The stable algorithm behind Theorem~\ref{thm:A}, on $400$ uniform points in a $4\times4$ grid of cells. (a) Each cell's tour is solved separately (grey), and consecutive cells in serpentine order are joined by deleting one edge in each and reconnecting (orange join edges). (b) One point is moved to a fresh uniform position (open circle to filled circle) and the algorithm is rerun. Only edges in the two cells the point leaves and enters can change, and here only three edges are removed and three added (dark); all joins are unchanged. In the proof the cells hold $\Theta(\log^2 n)$ points, so one step changes $O(\log^2 n)$ edges.}
\label{fig:karp}
\end{figure}

Any OGP barrier for random planar TSP must therefore live at $\varepsilon=o(1/\log n)$, i.e.\ at absolute excess $o(\sqrt n/\log n)$.

\begin{theorem}[no OGP without chaos]\label{thm:B}
Suppose that, with high probability,
\[
 \max_k\,|E(T^\ast(X^{(k)}))\,\triangle\,E(T^\ast(X^{(k+1)}))|\le\delta n .
\]
Then for every $\varepsilon\ge0$, $\mathrm{OGP}(\varepsilon,\nu_1,\nu_2)$ fails for every band $0<\nu_1<\nu_2<1$ with $\nu_2-\nu_1>\delta$. In particular, under
\begin{itemize}
 \item[(L)] there is $r_n=o(n)$ such that, with high probability, $\max_k|E(T^\ast(X^{(k)}))\triangle E(T^\ast(X^{(k+1)}))|\le r_n$,
\end{itemize}
$\mathrm{OGP}(\varepsilon,\nu_1,\nu_2)$ fails for every $\varepsilon\ge0$ and every fixed band.
\end{theorem}

\begin{proof}
Apply Lemma~\ref{lem:interp} with $A=T^\ast$, which is $\varepsilon$-optimal for every $\varepsilon$ and has $s\le\delta$; the lemma's hypothesis is $\delta<\nu_2-\nu_1$. Its endpoint condition, $q(T^\ast(X^{(0)}),T^\ast(X^{(n)}))\le\nu_1$, holds with high probability by the independent-endpoints step in the proof of Theorem~\ref{thm:A}, which uses only that the map commutes with relabelling. Under (L), $\delta=r_n/n\to0$, so every fixed band is covered for $n$ large.
\end{proof}

The quantitative form makes the hypothesis a measurable threshold rather than an asymptotic condition: to exclude a band of width $w$ it is enough that one resampled point changes fewer than $wn$ edges of the optimum.

\begin{remark}
Under (L), OGP arguments, and low-degree arguments that go through the overlap-gap mechanism, cannot show hardness of random planar TSP at any accuracy. This is not the same as ruling out every stability-based argument: for the binary perceptron, stable algorithms have been shown unable to find isolated solutions by an argument that does not use the overlap gap property \cite{Gong26}, and we do not know whether an analogue exists here. An OGP barrier needs the optimum to be \emph{chaotic} in the strong sense used in this note: a single resampled point must rewire a constant fraction of the tour. This is not chaos in the usual sense of \cite{Chatterjee14}, in which the optimiser decorrelates once a small fraction of the input is resampled; (L) does not exclude that, since $\varepsilon n$ steps of $o(n)$ edges each can change the whole tour. On a single instance, the excess cost of tours at edge distance $\delta$ from the optimum scales as $\delta^3$ in Monte Carlo studies \cite{AldousPercus03}, and Euclidean TSP shows no numerical signature of replica-symmetry breaking in two or more dimensions \cite{Schawe18}; both point away from a single-instance gap. Assumption (L) would follow from a stabilisation property of the TSP optimum in the sense of Penrose and Yukich \cite{PenroseYukich01,PenroseYukich03}, which, as far as we know, is not proved.

In the language of Boolean analysis, the expected number of edges that one resampled point changes is the sum of that point's influences on the edge indicators of the optimum, and (L) bounds the largest such sum. It should not be confused with noise stability. Noise sensitivity \cite{BKS99} concerns resampling a small constant fraction of the points and is the Boolean counterpart of chaos in the sense of \cite{Chatterjee14}; small influences do not exclude it and, for Boolean functions, are what produce it \cite{BKS99}. The Fourier machinery developed for percolation controls the spectrum of a function through the revealment of a randomised algorithm that computes it \cite{OSSS05,SchrammSteif10} --- of which the window rule of Definition~\ref{def:window} is one, with revealment $O(r^2/n)$, wherever it is correct --- and continuum versions exist for Poisson and Voronoi models \cite{ABGM14}. We have not pursued this; it bears on whether the optimum is noise sensitive, which is a different question from (L).
\end{remark}

\begin{remark}[relation to known stability results]
Chatterjee and Ray \cite{ChatterjeeRay24} study the same one-point perturbation for random Euclidean TSP in $[0,1]^d$, $d\ge2$: each point in turn is replaced by an independent copy, separately, and the instance is re-solved. They prove that for all $\varepsilon,\delta>0$ there is $K(\varepsilon,\delta)$, not depending on $n$, such that with probability at least $1-\delta$ all but $\varepsilon n$ of the $n$ perturbed optimal tours lie in $K$ balls of radius $\varepsilon$ in the normalised edge distance $|E\triangle E'|/n$. This rules out a proliferation of macroscopically different optima, but it allows a single move to change a constant fraction of the edges, provided the result lands in one of finitely many clusters. Assumption (L) is the strictly stronger statement that every move along the path changes only $o(n)$ edges, so Theorem~\ref{thm:B}'s hypothesis does not follow from \cite{ChatterjeeRay24}. Su \cite{Su26} proves joint Gaussian fluctuations for the planar TSP, matching and Held--Karp costs by a boundary-comparison method, motivated by the remark that a local change can alter the optimal solution far away. That work controls costs, not the optimal edge set.
\end{remark}

\begin{remark}[what closing the OGP route does not give]
Ruling out an overlap gap is a statement about a method of proof, not about tractability. An overlap gap is not in general predictive of hardness: Li and Schramm \cite{LiSchramm25} show that the shortest $s$--$t$ path problem, which is solvable in polynomial time, has the overlap gap property both in sparse random graphs and in complete graphs with exponential edge weights. Theorems~\ref{thm:A} and \ref{thm:B} should therefore be read as closing one route to a hardness proof. Evidence about tractability itself, in this note, comes from Theorem~\ref{thm:C} and from Section~\ref{sec:numerics}.
\end{remark}

\section{Small gadgets and the coupling range}

Rescale to a density-one point pattern in a box of side $\sqrt n$; distances below are in units of the mean spacing.

\begin{proposition}[natural gadgets are small]\label{prop:D}
Let $\Pi$ be a Poisson process of intensity $1$ on a box $B$ of area $n$. Fix a configuration $(0,c_2,\dots,c_k)$ in $\mathbb R^2$ and a tolerance $\delta$ with $\pi\delta^2<1$. Call an ordered $k$-tuple of distinct points $(y_1,\dots,y_k)$ of $\Pi$ a \emph{$\delta$-copy} if $|y_j-y_1-c_j|\le\delta$ for $j=2,\dots,k$. The number $N_k$ of $\delta$-copies satisfies
\[
 \E N_k\le n\,(\pi\delta^2)^{k-1}.
\]
Hence, if $k\ge 1+(\log n+\omega(1))/\log(1/(\pi\delta^2))$, there is no $\delta$-copy with high probability. A solver that sees only one copy, $O(\log n)$ points, needs at most $2^{O(\sqrt{\log n})}$ time \cite{deBerg23}.
\end{proposition}

\begin{proof}
By the multivariate Mecke formula, $\E N_k=\int_B\prod_{j\ge2}|B\cap D(y_1+c_j,\delta)|\,dy_1\le|B|\,(\pi\delta^2)^{k-1}$, where $D(z,\delta)$ is the disc of radius $\delta$ about $z$. Markov's inequality gives the rest.
\end{proof}

Super-polynomial average-case hardness must therefore come from the tour \emph{coupling} gadgets over distance. The worst-case reductions do this with long chains of points (``wires''), but a chain of $L$ points at below-typical spacing has probability $e^{-\Theta(L)}$ in a random instance.

\begin{definition}[window rule]\label{def:window}
For a point $x$ and radius $r$, let $W_r(x)$ be the two edges at $x$ in the optimal tour of the points within distance $r$ of $x$, solved as a standalone instance (the \emph{free-boundary} rule; near the boundary of the square the window is its intersection with the square). Let $p(r)$ be the supremum over positions of $\Pr(W_r(x)\ne T^\ast(x))$, and let $r^\ast_n$ be the least $r$ such that, for every $r'\ge r$, with probability at least $1-1/\log n$ we have $W_{r'}(x)=T^\ast(x)$ at every point $x$ simultaneously. By a union bound it is enough that $n\,p(r')\le1/\log n$ for all $r'\ge r$, and $r^\ast_n\le\sqrt{2n}$ always, since a window that covers the box returns the optimum.
\end{definition}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig4_window_rule.png}
\caption{The free-boundary window rule on one density-one Poisson disc, zoomed to the $9\times9$ region around the centre point (dark). Each panel shows the optimal tour (LKH) of the points within distance $r$ of the centre, with the window edge dashed where it is in view and points outside the window in light grey. The centre's two tour edges (orange) change from $r=2$ to $r=4$ and again from $r=4$ to $r=8$, then stay the same at $r=16$. The probability $p(r)$ that the window's answer at the centre is still wrong is what Theorem~\ref{thm:C} turns into a running time.}
\label{fig:window}
\end{figure}

\begin{theorem}[coupling range bounds exact hardness]\label{thm:C}
Random planar TSP can be solved exactly, with probability at least $1-1/\log n$, in time $n\,2^{O(r^\ast_n)}$ by an algorithm given $r^\ast_n$. Consequently:
\begin{itemize}
 \item $p(r)\le e^{-cr}$ gives $r^\ast_n=O(\log n)$ and polynomial time;
 \item $p(r)\le e^{-cr^\gamma}$ gives time $n\exp(O((\log n)^{1/\gamma}))$;
 \item $p(r)\le Cr^{-a}$ gives only $r^\ast_n\le n^{1/a+o(1)}$ and time $\exp(n^{1/a+o(1)})$, no better than the worst-case $2^{O(\sqrt n)}$ \cite{deBerg23} when $a\le2$.
\end{itemize}
The same holds for any local rule in place of the free-boundary one.
\end{theorem}

\begin{proof}
Each window holds $O(r^2)$ points with high probability and is solved in $2^{O(r)}$ time by \cite{deBerg23}. On the event that defines $r^\ast_n$, the union over $x$ of the edges $W_{r^\ast_n}(x)$ is exactly $T^\ast$.
\end{proof}

\begin{remark}[the bound is non-uniform]
$r^\ast_n$ is defined through the optimum, so it is not available to the algorithm, and Theorem~\ref{thm:C} is stated with it supplied as advice. Searching over $r=1,2,4,\dots$ and stopping at the first radius whose windows agree on a single Hamiltonian cycle costs only a constant factor more, since the geometric sum is dominated by its last term, and with probability at least $1-1/\log n$ it halts at a radius below $2r^\ast_n$, because the rule is then correct at the first tested radius that is at least $r^\ast_n$. But that stopping rule is necessary and not sufficient: the windows can agree on a Hamiltonian cycle that is not the optimum, and we know of no certificate that would rule this out. Closing the gap between the theorem and a uniform algorithm is the question of whether the local rule can be made self-certifying.
\end{remark}

\section{Numerical evidence}\label{sec:numerics}

All tours are from LKH \cite{Helsgaun00} via the \texttt{elkai} package and are not certified optimal; solver noise was estimated by re-solving with permuted labels or by a local forced-boundary re-solve, as stated.

\paragraph{No chaos.}
Moving one point changed a median of $9.5$, $5$ and $2$ edges of the tour (other than the moved point's own) at $n=250$, $500$, $1000$, with maxima of $37$, $56$, $39$ among converged instances, i.e.\ at most $0.148$, $0.112$, $0.039$ of $n$; every changed edge lay within $23$ mean spacings of the moved point. Read through the quantitative form of Theorem~\ref{thm:B}, these fractions are the band widths that the moves we made would exclude: at $n=1000$, every band wider than $0.039$. That is an observation about twelve moves on uncertified tours, not an instance of the theorem, which needs the bound to hold along a whole resampling path with high probability; but it is the form in which the hypothesis can be tested at all. Along a one-by-one resampling path at $n=500$, the overlap with the original tour fell smoothly from $0.994$ and $0.970$ after one point to $0.154$ and $0.174$ after $250$.

\begin{figure}[!t]
\centering
\includegraphics[width=\textwidth]{fig5_numerics.png}
\caption{Locality of the optimum, numerically. (a) Number of optimal-tour edges, other than the moved point's own, that change when one point is moved to a fresh uniform position, for $24$, $18$ and $12$ moves at $n=250$, $500$, $1000$. Bars are medians over converged instances; open markers flag instances where a relabelled re-solve changed more than $4$ edges. The dashed line is $0.1n$, roughly what chaos would need. (b) Fraction of $200$ density-one Poisson discs (radius $22$, a point at the centre) in which the centre's neighbours differ between the window of radius $r$ and the next radius, for the TSP (LKH), the minimum 2-factor and the minimum matching (both exact, on the $12$-nearest-neighbour graph; the 2-factor at zero optimality gap). Bars are 95\% normal-approximation intervals. (c) Fitted decay length $\xi$ of the free-boundary rule's failure probability in uniform boxes of $n=1000$ to $8000$ points, with 95\% bootstrap intervals over centres; the table in the text gives the values.}
\label{fig:main}
\end{figure}

\paragraph{Box sizes $n=1000$ to $8000$.}
With 30 centres per instance and radii $2$--$10$, the decay length $\xi$ of the free-boundary rule's failure probability (least squares on $\log p$ against $r$) was:

\begin{center}
\begin{tabular}{rrrrr}
\toprule
$n$ & box side & centres & $\xi$ (95\% bootstrap) & global tour locally wrong \\
\midrule
1000 & 31.6 & 120 & 7.6 (5.8--10.4) & 1/120 \\
2000 & 44.7 & 120 & 6.4 (4.6--8.9) & 3/120 \\
4000 & 63.2 & 90 & 7.2 (5.1--10.7) & 4/90 \\
8000 & 89.4 & 60 & 13.9 (8.5--27.8) & 1/60 \\
\bottomrule
\end{tabular}
\end{center}

The slope of $\log\xi$ against $\log\sqrt n$ is $0.55$ (95\% bootstrap interval $[0.04,1.18]$), which excludes neither saturation ($0$) nor growth proportional to the box ($1$). If the growth is real, one reading is that the measurement is limited by the box rather than by the problem; these data cannot say.

\paragraph{Infinite plane.}
In $200$ independent density-one Poisson discs of radius $22$ with a point at the centre, the fraction of samples whose centre edges differ between the windows of radius $r$ and of the next radius up (about $1.4r$) was

\begin{center}
\begin{tabular}{lccccccc}
\toprule
$r\to$ next & 2$\to$3 & 3$\to$4 & 4$\to$5.5 & 5.5$\to$8 & 8$\to$11 & 11$\to$16 & 16$\to$22\\
\midrule
disagreement & 0.705 & 0.530 & 0.520 & 0.360 & 0.270 & 0.215 & 0.150\\
\bottomrule
\end{tabular}
\end{center}

A repeat solve of the radius-$22$ window changed nothing in $40$ of $40$ samples. Binomial maximum-likelihood fits on $r\ge3$ give an exponential $0.74\,e^{-r/9.1}$ (decay length 95\% interval $7.1$--$11.6$) and a power law $1.29\,r^{-0.75}$ (exponent $0.60$--$0.92$); the log-likelihood difference has bootstrap interval $[-4.5,3.9]$, so neither is preferred. The fits differ fifteen-fold only at $r\approx45$ (about $6400$ points per window). These decay lengths describe the accessible range, $r\le22$, and are not estimates of a tail.

\paragraph{A boundary-aware rule.}
Free boundaries force a single closed cycle inside the window, which misrepresents how the global tour enters and leaves it, so slow decay could be an artefact of the rule. To test this, on the first $100$ of the same discs we took a cheap global tour $H$ (an LKH tour of the disc with every point jittered by $0.3$ spacings), kept $H$'s crossings of each window boundary as forced zero-cost edges, and re-solved the inside of the window exactly. Both rules were scored against the radius-$22$ tour of the same disc:

\begin{center}
\begin{tabular}{lcccccc}
\toprule
$r$ & 2 & 3 & 4 & 5.5 & 8 & 11\\
\midrule
boundary-aware rule wrong & 0.58 & 0.45 & 0.37 & 0.33 & 0.31 & 0.25\\
free-boundary rule wrong & 0.62 & 0.47 & 0.40 & 0.40 & 0.30 & 0.20\\
\bottomrule
\end{tabular}
\end{center}

No radius differs significantly (Fisher $p=0.38$--$1.0$), every forced edge was used, and the fitted decay lengths overlap: $10.8$ (95\% bootstrap $7.0$--$20.7$) for the boundary-aware rule and $8.5$ ($6.0$--$13.3$) for the free-boundary rule. The heuristic $H$ itself was wrong at the centre in $80\%$ of samples, so its boundary crossings are noisy; with this $H$, keeping the boundary crossings does not make the optimum more local. A heuristic much closer to the optimum might.

\paragraph{Polynomial-time relatives decay just as slowly.}
To see whether the slow decay comes from the TSP's connectivity constraint, we ran the same nested-window test, on the same $200$ discs, for two problems that drop it and are solvable in polynomial time: the minimum-weight \emph{2-factor} (every point of degree $2$, subtours allowed), solved exactly as an integer program (HiGHS, relative optimality gap $0$), and the minimum-weight \emph{matching}, solved exactly by the blossom algorithm. Both were solved on the $12$-nearest-neighbour graph of each window.

\begin{center}
\begin{tabular}{lccccccc}
\toprule
$r\to$ next & 2$\to$3 & 3$\to$4 & 4$\to$5.5 & 5.5$\to$8 & 8$\to$11 & 11$\to$16 & 16$\to$22\\
\midrule
TSP & 0.705 & 0.530 & 0.520 & 0.360 & 0.270 & 0.215 & 0.150\\
2-factor & 0.625 & 0.400 & 0.325 & 0.215 & 0.165 & 0.145 & --\\
matching & 0.350 & 0.270 & 0.295 & 0.250 & 0.200 & -- & --\\
\bottomrule
\end{tabular}
\end{center}

The fitted decay lengths over this range are $9.1$ (95\% bootstrap $7.2$--$11.7$) for the TSP, $7.0$ ($5.0$--$10.4$) for the 2-factor and $14.9$ ($7.5$--$107$) for matching; as above, these summarise the accessible range and are not tail estimates. The matching result is not a parity effect: window pairs whose point counts have the same parity disagree at rates close to those whose counts differ (for example $0.19$ and $0.21$ at $r=8\to11$). So, at the radii reachable here, the slow decay of the free-boundary rule is shared by problems in P (Figure~\ref{fig:main}b). It reflects how far a window boundary's influence reaches into an optimal degree-constrained structure, not the global connectivity of the tour, and it is not evidence of hardness. This is consistent with what is known rigorously for matching: for a one-colour Poisson process on the line, there are almost surely exactly two minimal (total-length) matchings, and neither is a factor of the points, so the optimum is not locally determined even there \cite{HJW22}. In dimension $d\ge2$ invariant minimal matching schemes exist \cite{HJW22}; whether the planar one is unique or locally determined is not settled in the part of \cite{HJW22} that we read. Conversely, Theorem~\ref{thm:C} is only a sufficient condition: a fast-decaying $p(r)$ gives an algorithm, but slow decay of this particular rule rules nothing out.

\begin{figure}[!t]
\centering
\includegraphics[width=0.55\textwidth]{fig6_addone_2factor.png}
\caption{Long-range influence in a problem in P. The exact minimum 2-factor (every point of degree $2$, subtours allowed; $12$-nearest-neighbour graph, MIP at zero optimality gap) of one density-one Poisson disc of radius $22$ with about $1500$ points, solved with and without the centre point. Removing the centre (black) swaps the edges along one alternating chain that runs to the edge of the disc: $69$ edges are lost (dark) and $70$ gained (orange dashes), the farthest $21.9$ spacings from the centre. This happened in $3$ of $21$ discs; in $9$ only one edge changed.}
\label{fig:addone}
\end{figure}

\paragraph{Add-one influence.}
Theorem~\ref{thm:B} concerns influence rather than windows, so on $21$ of the same discs we removed the centre point and re-solved the whole disc. For the exact 2-factor, the number of changed edges (other than the centre's own) had median $5$ and maximum $193$; in $9$ of $21$ discs only one edge changed, but in $3$ the change ran as a single alternating chain from the centre to at least $18$ spacings away, near the disc's edge (Figure~\ref{fig:addone}). These 2-factor numbers are from solves at zero optimality gap; at the solver's default relative gap of $10^{-4}$, solutions that differ far from the centre at a cost of a few hundredths of a spacing are accepted, and that earlier run overstated the effect ($7$ of $21$ discs reaching the edge). The exact matching changed a median of $89$ edges and reached the edge in $18$ of $21$ discs, as expected, since removing a point flips the parity and forces an alternating path from the centre to a point that gains or loses its partner, which is typically far away. For the TSP (LKH, $2$ restarts) the median was $25$ and the maximum $273$, but a relabelled re-solve changed $60$ and $31$ edges in $2$ of $5$ checks, so at about $1500$ points solver noise is of the same size as the effect. Again a problem in P, the 2-factor, shows long-range influence at this scale. Neither windows nor influence, measured at sizes reachable with exact or near-exact solvers, separates the TSP from its polynomial-time relatives.

\paragraph{Margin radius and margin cost.}
Both measurements above compare a solution with a reference solution, and for the TSP that reference is heuristic. For the 2-factor and the matching one can avoid a reference entirely. Any two feasible solutions of either problem differ by a union of alternating cycles, each exchangeable on its own, so the centre's answer is settled by the cheapest single alternating cycle through it. We therefore solved each disc twice, exactly: once unconstrained, and once with the centre forbidden from keeping its optimal edges. Write $\Delta(x)$ for the extra length of the constrained optimum, the \emph{margin cost}, and $\rho(x)$ for the distance from the centre to the farthest point of the difference, the \emph{margin radius}. In all $400$ discs solved this way the two optima differed by exactly one alternating cycle, and the centre lay on it, as the exchange argument predicts.

\begin{center}
\begin{tabular}{lccccc}
\toprule
 & discs & median $\rho$ & quartiles of $\rho$ & $\rho$ at the disc edge & median $\Delta$\\
\midrule
2-factor & 200 & 2.4 & 1.2 / 12.2 & 32 & 0.138\\
matching & 200 & 2.2 & 1.1 / 14.8 & 31 & 0.309\\
\bottomrule
\end{tabular}
\end{center}

\begin{figure}[!tb]
\centering
\includegraphics[width=\textwidth]{fig7_margin_radius.png}
\caption{The cheapest competing answer at the centre, measured without any reference solution. Each disc is solved twice exactly, once unconstrained and once with the centre forbidden from keeping its optimal edges; the two optima differ by a single alternating cycle through the centre. (a) Probability that this cycle reaches beyond radius $r$, for the exact 2-factor and the exact matching, with the free-boundary window disagreement of the 2-factor for comparison. In about one disc in six the cycle reaches the edge of the radius-$22$ disc, beyond which its reach cannot be seen; Figure~\ref{fig:paired} tests how much the disc edge itself shapes these radii. (b) The extra length of the constrained optimum against the radius it reaches; open markers are the censored discs. The two are uncorrelated, so a competitor that reaches far is not thereby cheap. Bars in (a) are 95\% normal-approximation intervals; both runs cover all $200$ discs.}
\label{fig:margin}
\end{figure}

Two things follow. First, at small radii the margin and the window test tell the same story: for the 2-factor, $\Pr(\rho>r)$ is $0.56$ and $0.45$ at $r=2$ and $3$, against a window disagreement of $0.625$ and $0.400$, and for half the centres the cheapest competitor lies within $2$--$2.5$ spacings. Second, and against our expectation, at larger radii the margin tail is the heavier of the two. The survival function $\Pr(\rho>r)$ falls only from $0.34$ to $0.21$ for the 2-factor between $r=5.5$ and $r=16$, and from $0.36$ to $0.23$ for matching, while the window disagreement of the 2-factor over the same range falls from $0.215$ to $0.145$. The two are different quantities --- a far-reaching cheapest competitor does not by itself make a window wrong --- but the margin shows something the window test at these radii cannot: in $32$ and $31$ of the $200$ discs the cheapest competitor runs to the edge of the sample, beyond which its reach is censored (Figure~\ref{fig:margin}a). Resolving whether $p(r)$ decays exponentially or as a power law needs discs several times larger, where the exact 2-factor is currently out of reach.

Margin cost and margin radius are essentially uncorrelated (Spearman $0.05$, $p=0.45$ for the 2-factor; $0.12$, $p=0.08$ for matching), so the long-range competitors are not near-ties that a solver might produce by accident. Among the discs whose competitor reaches the disc edge its cost spans more than two orders of magnitude, $0.004$ to $0.621$ spacings for the 2-factor and $0.006$ to $1.644$ for matching (Figure~\ref{fig:margin}b).

\paragraph{Does the disc decide the answer?} A competitor that runs to the boundary may be telling us about the boundary rather than about the point. We tested this directly for the matching, where the solve is cheap enough to repeat at a larger scale. We drew $200$ discs of radius $32$ (about $3200$ points) with a point at the centre and measured the centre's margin twice on each realisation: once on the points within radius $22$, which is what the run above could see, and once on the whole disc. Because the two share a realisation, the pair says what the smaller view got wrong, disc by disc.

\begin{figure}[!tb]
\centering
\includegraphics[width=\linewidth]{fig9_paired_radius.png}
\caption{The same $200$ realisations measured twice, on the radius-$22$ sub-disc and on the whole radius-$32$ disc, for the exact minimum-weight matching. (a) The two margin radii against each other; points on the diagonal are the $125$ discs the extra annulus leaves untouched, and the dotted lines mark the two disc edges. The vertical stripe at $22$ and the horizontal stripe at $32$ are the censored discs of each view: a competitor censored in one view is frequently local in the other, and the traffic runs both ways. (b) The survival function in each disc. Individual discs move a great deal; the distribution barely moves. Bars are 95\% normal-approximation intervals.}
\label{fig:paired}
\end{figure}

Individually, the smaller view is often wrong, and in both directions. On $125$ of the $200$ discs the two measurements agree exactly. Of the $27$ whose competitor reached the radius-$22$ edge, $17$ turn out not to be long-range at all once the boundary moves out --- $10$ of those settle within $3$ spacings --- while only $5$ still reach the larger edge. But $15$ of the $173$ that looked settled at radius $22$ acquire a competitor that runs to the radius-$32$ edge, half of them from an apparent margin radius under $2$ spacings. Censoring is therefore not a one-sided bias: the boundary both manufactures long-range competitors and conceals them, and $\rho$ at a fixed disc size is not an intrinsic property of the point. The per-disc rank correlation between the two measurements is only $0.60$.

Collectively, however, the distribution is stable. The median margin radius is $2.23$ at radius $22$ and $2.22$ at radius $32$, the lower quartile $1.26$ against $1.24$, and the survival function moves by at most $0.04$ at every radius we tabulate, from $0.21$ to $0.20$ beyond $r=16$ (Figure~\ref{fig:paired}b); the upper quartile, which sits where the curve is nearly flat, moves from $11.1$ to $7.5$. The censored fraction is $14\%$ at radius $22$ and $10\%$ at radius $32$, a fall of the size the ratio of boundary to area would predict but also within sampling error (Fisher $p=0.35$); the $14\%$ here and the $16\%$ reported above are the same quantity measured on two independent ensembles. So the tail measured above is not an artefact of the radius-$22$ disc, even though a given disc in it may be; what the two disc sizes do not settle is the behaviour past $32$, where $10\%$ of competitors still run off the edge.

We did not measure $\rho$ for the TSP: the exchange decomposition does not hold there, so the quantity is not defined in the same way, and any surrogate would reintroduce the heuristic the measurement is meant to remove.

\section{Open problems}

\begin{enumerate}
 \item Does the minimum-weight matching or 2-factor of a planar Poisson process stabilise, i.e.\ have a window rule whose error decays exponentially? Both are in P and show the same slow decay as the TSP numerically. For matching on the line the answer is no \cite{HJW22}; the planar case is the natural first test of any stabilisation technique.
 \item Can the cluster bound of \cite{ChatterjeeRay24} be sharpened to assumption (L) --- a single cluster containing the unperturbed optimum, with no exceptional moves --- or at least to a bound $\delta<\nu_2-\nu_1$ for a band of interest? That would close the OGP route to hardness at every accuracy (Theorem~\ref{thm:B}).
 \item Is the optimal tour of a Poisson process stabilising, i.e.\ does $p(r)$ decay exponentially for some local rule? A proof would make random planar TSP exactly solvable in polynomial time on average (Theorem~\ref{thm:C}) and would prove (L), closing the OGP route (Theorem~\ref{thm:B}).
 \item Conversely, is there a mechanism by which the optimum is critical, with $p(r)$ decaying as a power law? Even then, without chaos no OGP certificate exists. Deciding this empirically needs samples several times larger than those used here, since the margin measurement of Section~\ref{sec:numerics} is censored by the sample at about $20$ spacings, and the paired test still finds $10\%$ of competitors running off the edge at radius $32$.
 \item Is the optimal tour noise sensitive in the sense of \cite{BKS99}, that is, chaotic in the sense of \cite{Chatterjee14}: does resampling a small fraction of the points decorrelate it? This is a different question from (L), which bounds the effect of a single point. The randomised-algorithm bounds of \cite{OSSS05,SchrammSteif10} apply to the window rule wherever it is correct, and the continuum theory for Poisson and Voronoi models \cite{ABGM14} is the natural setting.
 \item The remaining route to hardness is a worst-case-to-average-case embedding, as in Frieze and Pegden's result for scale-free heuristics, combined with Proposition~\ref{prop:D}: how much hardness can $\Theta(\log n)$-point gadgets carry when coupled through the global tour?
\end{enumerate}


\begin{thebibliography}{99}
\bibitem{ABGM14} D.~Ahlberg, E.~Broman, S.~Griffiths and R.~Morris, Noise sensitivity in continuum percolation, \emph{Israel J.\ Math.} 201 (2014), \href{https://doi.org/10.1007/s11856-014-1038-y}{doi:10.1007/s11856-014-1038-y}.
\bibitem{AldousPercus03} D.~J. Aldous and A.~G. Percus, Scaling and universality in continuous length combinatorial optimization, \emph{PNAS} (2003), \href{https://doi.org/10.1073/pnas.1635191100}{doi:10.1073/pnas.1635191100}.
\bibitem{ABCC06} D.~L. Applegate, R.~E. Bixby, V.~Chv\'atal and W.~J. Cook, \emph{The Traveling Salesman Problem: A Computational Study}, Princeton University Press (2006), \href{https://doi.org/10.1515/9781400841103}{doi:10.1515/9781400841103}.
\bibitem{Arora98} S.~Arora, Polynomial time approximation schemes for Euclidean traveling salesman and other geometric problems, \emph{J.\ ACM} 45 (1998), \href{https://doi.org/10.1145/290179.290180}{doi:10.1145/290179.290180}.
\bibitem{BHH59} J.~Beardwood, J.~H. Halton and J.~M. Hammersley, The shortest path through many points, \emph{Proc.\ Cambridge Philos.\ Soc.} 55 (1959), \href{https://doi.org/10.1017/S0305004100034095}{doi:10.1017/S0305004100034095}.
\bibitem{BKS99} I.~Benjamini, G.~Kalai and O.~Schramm, Noise sensitivity of Boolean functions and applications to percolation, \emph{Publ.\ Math.\ IHES} 90 (1999), \href{https://doi.org/10.1007/BF02698830}{doi:10.1007/BF02698830}.
\bibitem{BertsimasVanRyzin91} D.~J. Bertsimas and G.~van Ryzin, A stochastic and dynamic vehicle routing problem in the Euclidean plane, \emph{Oper.\ Res.} 39 (1991), \href{https://doi.org/10.1287/opre.39.4.601}{doi:10.1287/opre.39.4.601}.
\bibitem{BreslerHuang21} G.~Bresler and B.~Huang, The algorithmic phase transition of random $k$-SAT for low degree polynomials, \emph{FOCS} (2021), \href{https://doi.org/10.1109/FOCS52979.2021.00038}{doi:10.1109/FOCS52979.2021.00038}.
\bibitem{Chatterjee14} S.~Chatterjee, Superconcentration and chaos, in \emph{Superconcentration and Related Topics}, Springer (2014), \href{https://doi.org/10.1007/978-3-319-03886-5_3}{doi:10.1007/978-3-319-03886-5\_3}.
\bibitem{ChatterjeeRay24} S.~Chatterjee and S.~Ray, On the stability of solutions to random optimization problems under small perturbations, preprint \href{https://arxiv.org/abs/2410.21513}{arXiv:2410.21513} (2024).
\bibitem{deBerg23} M.~de Berg, H.~L. Bodlaender, S.~Kisfaludi-Bak and S.~Kolay, An ETH-tight exact algorithm for Euclidean TSP, \emph{SIAM J.\ Comput.} (2023), \href{https://doi.org/10.1137/22M1469122}{doi:10.1137/22M1469122}.
\bibitem{FriezePegden16} A.~Frieze and W.~Pegden, Separating subadditive Euclidean functionals, \emph{Random Struct.\ Alg.} (2016), \href{https://doi.org/10.1002/rsa.20706}{doi:10.1002/rsa.20706}.
\bibitem{GamarnikSudan17} D.~Gamarnik and M.~Sudan, Limits of local algorithms over sparse random graphs, \emph{Ann.\ Probab.} 45 (2017), \href{https://doi.org/10.1214/16-AOP1114}{doi:10.1214/16-AOP1114}.
\bibitem{GJW20} D.~Gamarnik, A.~Jagannath and A.~S. Wein, Low-degree hardness of random optimization problems, \emph{FOCS} (2020), \href{https://doi.org/10.1109/FOCS46700.2020.00021}{doi:10.1109/FOCS46700.2020.00021}.
\bibitem{Gamarnik21} D.~Gamarnik, The overlap gap property: a topological barrier to optimizing over random structures, \emph{PNAS} (2021), \href{https://doi.org/10.1073/pnas.2108492118}{doi:10.1073/pnas.2108492118}.
\bibitem{Gamarnik23} D.~Gamarnik, Barriers for the performance of graph neural networks (GNN) in discrete random structures, \emph{PNAS} 120 (2023), \href{https://doi.org/10.1073/pnas.2314092120}{doi:10.1073/pnas.2314092120}.
\bibitem{GGJ76} M.~R. Garey, R.~L. Graham and D.~S. Johnson, Some NP-complete geometric problems, \emph{STOC} (1976), \href{https://doi.org/10.1145/800113.803626}{doi:10.1145/800113.803626}.
\bibitem{Gong26} S.~Gong, B.~Huang, S.~Li and M.~Sellke, Stable algorithms cannot reliably find isolated perceptron solutions, preprint \href{https://arxiv.org/abs/2604.00328}{arXiv:2604.00328} (2026).
\bibitem{HeldKarp70} M.~Held and R.~M. Karp, The traveling-salesman problem and minimum spanning trees, \emph{Oper.\ Res.} 18 (1970), \href{https://doi.org/10.1287/opre.18.6.1138}{doi:10.1287/opre.18.6.1138}.
\bibitem{Helsgaun00} K.~Helsgaun, An effective implementation of the Lin--Kernighan traveling salesman heuristic, \emph{Eur.\ J.\ Oper.\ Res.} 126 (2000), \href{https://doi.org/10.1016/S0377-2217(99)00284-2}{doi:10.1016/S0377-2217(99)00284-2}.
\bibitem{HJW22} A.~E. Holroyd, S.~Janson and J.~W\"astlund, Minimal matchings of point processes, \emph{Probab.\ Theory Relat.\ Fields} 184 (2022), 571--611, \href{https://doi.org/10.1007/s00440-022-01151-y}{doi:10.1007/s00440-022-01151-y}.
\bibitem{HuangSellke22} B.~Huang and M.~Sellke, Tight Lipschitz hardness for optimizing mean field spin glasses, in \emph{2022 IEEE 63rd Annual Symposium on Foundations of Computer Science (FOCS)} (2022), \href{https://doi.org/10.1109/FOCS54457.2022.00037}{doi:10.1109/FOCS54457.2022.00037}.
\bibitem{JohnsonMcGeoch02} D.~S. Johnson and L.~A. McGeoch, Experimental analysis of heuristics for the STSP, in \emph{The Traveling Salesman Problem and Its Variations} (G.~Gutin and A.~P. Punnen, eds.), Kluwer (2002), \href{https://doi.org/10.1007/0-306-48213-4_9}{doi:10.1007/0-306-48213-4\_9}.
\bibitem{Karp77} R.~M. Karp, Probabilistic analysis of partitioning algorithms for the traveling-salesman problem in the plane, \emph{Math.\ Oper.\ Res.} 2 (1977), \href{https://doi.org/10.1287/moor.2.3.209}{doi:10.1287/moor.2.3.209}.
\bibitem{Kool19} W.~Kool, H.~van Hoof and M.~Welling, Attention, learn to solve routing problems!, \emph{ICLR} (2019), \href{https://doi.org/10.48550/arXiv.1803.08475}{arXiv:1803.08475}.
\bibitem{LiSchramm25} S.~Li and T.~Schramm, Some easy optimization problems have the overlap-gap property, \emph{COLT} (2025), PMLR 291:3582--3622, \href{https://doi.org/10.48550/arXiv.2411.01836}{arXiv:2411.01836}.
\bibitem{MezardParisi86} M.~M\'ezard and G.~Parisi, A replica analysis of the travelling salesman problem, \emph{J.\ Physique} 47 (1986), \href{https://doi.org/10.1051/jphys:019860047080128500}{doi:10.1051/jphys:019860047080128500}.
\bibitem{Mitchell99} J.~S.~B. Mitchell, Guillotine subdivisions approximate polygonal subdivisions: a simple polynomial-time approximation scheme for geometric TSP, $k$-MST, and related problems, \emph{SIAM J.\ Comput.} 28 (1999), \href{https://doi.org/10.1137/S0097539796309764}{doi:10.1137/S0097539796309764}.
\bibitem{OSSS05} R.~O'Donnell, M.~Saks, O.~Schramm and R.~A. Servedio, Every decision tree has an influential variable, \emph{FOCS} (2005), \href{https://doi.org/10.1109/SFCS.2005.34}{doi:10.1109/SFCS.2005.34}.
\bibitem{Papadimitriou77} C.~H. Papadimitriou, The Euclidean travelling salesman problem is NP-complete, \emph{Theor.\ Comput.\ Sci.} 4 (1977), \href{https://doi.org/10.1016/0304-3975(77)90012-3}{doi:10.1016/0304-3975(77)90012-3}.
\bibitem{PenroseYukich01} M.~D. Penrose and J.~E. Yukich, Central limit theorems for some graphs in computational geometry, \emph{Ann.\ Appl.\ Probab.} 11 (2001), \href{https://doi.org/10.1214/aoap/1015345393}{doi:10.1214/aoap/1015345393}.
\bibitem{PenroseYukich03} M.~D. Penrose and J.~E. Yukich, Weak laws of large numbers in geometric probability, \emph{Ann.\ Appl.\ Probab.} 13 (2003), \href{https://doi.org/10.1214/aoap/1042765669}{doi:10.1214/aoap/1042765669}.
\bibitem{RheeTalagrand89} W.~T. Rhee and M.~Talagrand, A sharp deviation inequality for the stochastic traveling salesman problem, \emph{Ann.\ Probab.} 17 (1989), \href{https://doi.org/10.1214/aop/1176991490}{doi:10.1214/aop/1176991490}.
\bibitem{Savla08} K.~Savla, E.~Frazzoli and F.~Bullo, Traveling salesperson problems for the Dubins vehicle, \emph{IEEE Trans.\ Automat.\ Control} 53 (2008), \href{https://doi.org/10.1109/TAC.2008.925814}{doi:10.1109/TAC.2008.925814}.
\bibitem{Schawe18} H.~Schawe, J.~K. Jha and A.~K. Hartmann, Replica symmetry and replica symmetry breaking for the traveling salesperson problem, \emph{Phys.\ Rev.\ E} 100, 032135 (2019), \href{https://doi.org/10.1103/PhysRevE.100.032135}{doi:10.1103/PhysRevE.100.032135}.
\bibitem{SchrammSteif10} O.~Schramm and J.~E. Steif, Quantitative noise sensitivity and exceptional times for percolation, \emph{Ann.\ of Math.} 171 (2010), \href{https://doi.org/10.4007/annals.2010.171.619}{doi:10.4007/annals.2010.171.619}.
\bibitem{Steele97} J.~M. Steele, \emph{Probability Theory and Combinatorial Optimization}, SIAM (1997), \href{https://doi.org/10.1137/1.9781611970029}{doi:10.1137/1.9781611970029}.
\bibitem{Su26} Z.-Y. Su, A boundary comparison method for Gaussian fluctuations in planar Euclidean optimization, preprint \href{https://arxiv.org/abs/2611.31241}{arXiv:2611.31241} (2026).
\bibitem{Trevisan00} L.~Trevisan, When Hamming meets Euclid: the approximability of geometric TSP and Steiner tree, \emph{SIAM J.\ Comput.} (2000), \href{https://doi.org/10.1137/S0097539799352735}{doi:10.1137/S0097539799352735}.
\bibitem{Vinyals15} O.~Vinyals, M.~Fortunato and N.~Jaitly, Pointer networks, \emph{NIPS} (2015), 2692--2700, \href{https://doi.org/10.48550/arXiv.1506.03134}{arXiv:1506.03134}.
\bibitem{Wastlund10} J.~W\"astlund, The mean field traveling salesman and related problems, \emph{Acta Math.} 204 (2010), \href{https://doi.org/10.1007/s11511-010-0046-7}{doi:10.1007/s11511-010-0046-7}.
\bibitem{Wein22} A.~S. Wein, Optimal low-degree hardness of maximum independent set, \emph{Math.\ Stat.\ Learn.} 4 (2022), \href{https://doi.org/10.4171/msl/25}{doi:10.4171/msl/25}.
\end{thebibliography}
\end{document}